\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{mathtools}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage[hidelinks]{hyperref}
\usepackage[capitalise,noabbrev]{cleveref}
\usepackage{todonotes}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\ex}{\operatorname{ex}}
\newcommand{\att}{\operatorname{att}}
\newcommand{\mult}{\operatorname{mult}}
\newcommand{\poly}{\operatorname{poly}}
\newcommand{\cF}{\mathcal{F}}
\newcommand{\cQ}{\mathcal{Q}}

\title{Subexponential Parameterized Algorithms for Pseudoforest
Deletion and Almost Forest Deletion}
\author{Serge Gaspers}
\date{UNSW Sydney, Australia}

\begin{document}
\maketitle

\begin{abstract}
  Sparse Ring CSPs on $n$ Boolean variables, which count satisfying
  assignments by the values of linear forms, can now be evaluated in time
  $2^{O(n/\sqrt{\log n})}$. Hence a vertex deletion problem is solvable
  in time $2^{o(k)}$ times a polynomial as soon as its instances can be
  compressed to $O(k)$ vertices and membership in its target class can be
  certified by local constraints on linearly many variables. Kundu, Panolan, Saurabh, Xue and Zehavi
  did this for $d$-Hitting Set and, with randomization, for Feedback
  Vertex Set, and left Pseudoforest Deletion open. We give a randomized
  algorithm for Pseudoforest Deletion with one-sided error running in time
  $2^{O(k/(\log k)^{1/38})}$ times a polynomial, using that pseudoforests
  are exactly the graphs with an orientation of out-degree at most one.
  For Almost Forest Deletion, which asks for a forest after deleting $k$
  vertices and $\ell$ edges, we obtain randomized time
  $2^{O(\kappa/(\log\kappa)^{1/38})}$ times a polynomial, with
  $\kappa=k+\ell$, by shifting the counting equation of Cut\&Count by the
  excess of the remaining graph. Solution sizes, this equation and
  isolating weights are exponents of indeterminates in a Ring CSP, so no
  counters are needed. Combining a $4k$-vertex kernel for the compression
  instances with Wu and Wang's counting algorithm solves Feedback Vertex
  Set deterministically in polynomial space and time $2^{k+o(k)}$ times a
  polynomial, improving the deterministic record $3.460^{k}$. 3-Path Vertex
  Cover is solvable deterministically with the exponent of the SAT
  algorithm. Finally, local encodings of the kind that work for
  pseudoforests cannot work for $r$-Pseudoforest Deletion with $r\ge2$,
  Cactus Vertex Deletion or Even Cycle Transversal. A formalisation in Lean~4 is
  described in \cref{sec:lean}.
\end{abstract}

\section{Introduction}

In October 2026 two preprints showed that the satisfying assignments of
a $d$-CNF formula with $n$ variables can be counted in time
$2^{O(n\log\log n/\sqrt{\log n})}$ times a polynomial
\cite{OpenAI2026eth,Anthropic2026eth}, so the Exponential Time
Hypothesis fails. The Ring CSP algorithms of \cite{Gaspers2026ringcsp}
extend this to constraints with values in any commutative ring: over
truncated polynomial rings, a sum over the satisfying assignments of
sparse Boolean constraints can be split by the values of linear forms,
which become exponents of indeterminates, at no extra variables
(\cref{thm:ringcsp}). Our algorithms use this as their only counting
tool. A parameterized problem needs more, because the number of vertices
is not bounded by the parameter $k$. Kundu, Panolan, Saurabh, Xue and Zehavi
\cite{Kundu2026aftereth} developed tools for this: a
solution-preserving sparsification of set families of bounded rank,
which gives $d$-Hitting Set in deterministic time $2^{o(k)}|I|^{O(1)}$,
and, combined with random sampling and tree reductions, a randomized
algorithm for Feedback Vertex Set in time $2^{o(k)}|I|^{O(1)}$, whose
proof they defer to a companion paper. They leave Pseudoforest Deletion
open \cite[Section~13]{Kundu2026aftereth}. We solve it and treat three
further problems; our algorithms follow their outline for Feedback
Vertex Set, and we prove every step we use. Tsur \cite{Tsur2026hfree} uses their randomized Feedback Vertex Set
algorithm for deletion to $\mathcal H$-free forests.

\paragraph{Problems and previous bounds.} Write $O^{*}(f(k))$ for
$f(k)|I|^{O(1)}$, where $|I|$ is the length of the input. A
\emph{pseudoforest} is a multigraph in which every component has at most
one cycle. \emph{Pseudoforest Deletion} asks for at most $k$ vertices
whose removal leaves a pseudoforest; the best previous bounds were
deterministic $O^{*}(3^{k})$ \cite{BodlaenderOO18} and randomized
$O^{*}(2.85^{k})$ \cite{GowdaLPPS24}. \emph{Almost Forest Deletion} asks
for at most $k$ vertices whose removal leaves a graph that becomes a
forest after removing at most $\ell$ edges \cite{RaiS18,LinFWCFL18}; the
best previous bound is randomized
$O^{*}(\min\{2.85^{k}8.54^{\ell},2.7^{k}36.61^{\ell},3^{k}1.78^{\ell}\})$
\cite{GowdaLPPS24}. The deterministic record for Feedback Vertex Set is
$O^{*}(3.460^{k})$ \cite{IwataK21}. \emph{$r$-Path Vertex Cover} asks for
at most $k$ vertices meeting every path on $r$ vertices; for $r=3$ the
best branching algorithm runs in time $O^{*}(1.713^{k})$ \cite{Tsur19},
and there is a kernel with $5k$ vertices \cite{XiaoK23}.

\paragraph{Results.} Write $\lambda(n)=\log\log n/\sqrt{\log n}$.

\begin{theorem}[\cref{thm:pd}]\label{thm:intro-pd}
  Pseudoforest Deletion has a randomized algorithm with one-sided error
  that runs in time $O^{*}(2^{O(k/(\log k)^{1/38})})$ on multigraphs.
\end{theorem}

\begin{theorem}[\cref{thm:afd}]\label{thm:intro-afd}
  Almost Forest Deletion has a randomized algorithm with one-sided error
  that runs in time $O^{*}(2^{O(\kappa/(\log\kappa)^{1/38})})$, where
  $\kappa=k+\ell$.
\end{theorem}

\begin{corollary}[\cref{thm:fvs}]\label[corollary]{thm:intro-fvs}
  Feedback Vertex Set can be solved deterministically in polynomial space
  and time $O^{*}(2^{k+O(k\lambda(k)\log\log k)})$.
\end{corollary}

\begin{theorem}[\cref{thm:pvc,cor:rpvc}]\label{thm:intro-pvc}
  $3$-Path Vertex Cover can be solved deterministically in polynomial
  space and time $O^{*}(2^{O(k\lambda(k))})$. For every fixed $r$,
  $r$-Path Vertex Cover can be solved deterministically in time
  $O^{*}(2^{O_r(k\lambda(k)\log\log k)})$.
\end{theorem}

The exponent of \cref{thm:intro-pd,thm:intro-afd} is that of the Feedback
Vertex Set algorithm of Kundu et al.\
\cite[Theorem~1.6]{Kundu2026aftereth} without its factor
$(\log\log k)^{3/19}$. In the first part of \cref{thm:intro-pvc} the
exponent equals that of the SAT algorithm, which Kundu et al.\ ask to
reach for $d$-Hitting Set \cite[Section~13]{Kundu2026aftereth}; the
second part follows from their $d$-Hitting Set algorithm.

\paragraph{Route of the proofs.} For Pseudoforest Deletion and Almost
Forest Deletion we compute a small modulator; mark disjoint connected
pieces with many edges to it; sample one such edge, whose end in the
modulator lies in the solution with probability $1-O(1/q)$ for a
trade-off parameter $q$; shorten long paths; encode the remaining
choices as a rank-three hitting-set family and sparsify it; and solve
each branch by one evaluation of a Ring CSP on $O(kq^{18})$ Boolean
variables, in which the solution size, the Cut\&Count equation and
isolating weights are exponents. Three steps are new.
\begin{itemize}[nosep]
  \item The hitting-set family has a new kind of set for an outside
    component with a cycle that hangs from the modulator by one edge
    (\cref{lem:family}).
  \item Pseudoforests are the multigraphs with an orientation of
    out-degree at most one (\cref{lem:orientation}), which local
    constraints check without parity or isolation (\cref{lem:pd-cnf}).
  \item For Almost Forest Deletion we use a forest modulator, keep the
    excess exactly through shortening and restoration, and shift the
    Cut\&Count equation by the excess (\cref{lem:afd-count}).
\end{itemize}
For Feedback Vertex Set, iterative compression leaves $2^{k+1}$
instances of Disjoint Feedback Vertex Set, each with a kernel of $4k$
vertices \cite{CaoCL15} that Wu and Wang's algorithm \cite{Wu2026fvscount}
solves in time $2^{o(k)}n^{O(1)}$. The same pipeline compresses
$r$-Pseudoforest Deletion with $r\ge2$, Cactus Vertex Deletion and Even
Cycle Transversal, but these classes have no local encoding of the kind
we use (\cref{sec:barrier}).

\section{Preliminaries and cited results}\label{sec:prelim}

Graphs are finite, undirected multigraphs; loops and parallel edges are
counted with multiplicity, and a loop adds 2 to the degree. $|I|$ is the
length of an encoding listing every edge occurrence, and $n=|V(G)|$.
For disjoint $X,Y\subseteq V(H)$, $E_H(X,Y)$ is the multiset of edges
with one end in each, and $c(H)$ is the number of components. The
\emph{excess} of $H$ is $\ex(H)=|E(H)|-|V(H)|+c(H)$: the least number of
edges whose removal leaves a forest. It is additive over components.
For $r\ge0$ let $\Pi_r$ be the class of multigraphs all of whose
components have excess at most $r$; $\Pi_0$ is the forests and $\Pi_1$
the pseudoforests. For a class $\Pi$, \emph{$\Pi$-Deletion} asks for
$S\subseteq V(G)$ with $|S|\le k$ and $G-S\in\Pi$; we call $S$ a
\emph{solution}. \emph{Almost Forest Deletion} asks for $S$ with
$|S|\le k$ and $\ex(G-S)\le\ell$.

We use the following elementary facts.
\begin{enumerate}[label=(F\arabic*),nosep]
  \item\label{f:del} Deleting an edge or a vertex does not increase the
    excess, and $\Pi_r$ is closed under deleting edges and vertices.
  \item\label{f:keep} Contracting a non-loop edge (keeping the loops and
    parallel edges that arise), subdividing an edge, adding a vertex of
    degree at most one, and adding a component that is a tree keep the
    excess of every component; adding a component in $\Pi_r$ keeps
    membership in $\Pi_r$.
  \item\label{f:count} If $K\in\Pi_r$ then $|E(K)|\le|V(K)|+(r-1)c(K)$;
    for every $K$, $|E(K)|=|V(K)|-c(K)+\ex(K)$.
\end{enumerate}

\paragraph{Satisfiability and Ring CSPs.}

\begin{theorem}[\cite{OpenAI2026eth,Anthropic2026eth}]\label{thm:sat}
  For every fixed $d$ there is a deterministic polynomial-space algorithm
  that counts the satisfying assignments of a $d$-CNF formula with $n$
  variables and $m$ clauses in time $(n+m)^{O(1)}2^{O(n\log\log
  n/\sqrt{\log n})}$.
\end{theorem}

We use \cref{thm:sat} only through the $d$-Hitting Set algorithm of
\cref{cor:rpvc}; our own algorithms count with Ring CSPs. For Boolean variables
$x_1,\dots,x_n$, a set $\Gamma$ of constraints on them, an integer
$b\ge1$ and coefficients $a_{j,i}\in\{0,\dots,W\}$ with $j\in[b]$ and
$i\in[n]$, let $N_v(\Gamma)$, for $v\in\{0,\dots,nW\}^{b}$, be the number
of assignments that satisfy every constraint of $\Gamma$ and have
$\sum_ia_{j,i}x_i=v_j$ for every $j\in[b]$. An \emph{at-most-one
constraint} on literals $y_1,\dots,y_a$, which may repeat, is satisfied
when at most one of them is true.

\begin{theorem}[\cite{Gaspers2026ringcsp}]\label{thm:ringcsp}
  Let $b\ge1$ and $A\ge1$ be fixed integers. All numbers $N_v(\Gamma)$ can
  be computed deterministically
  \begin{enumerate}[label=(\alph*),nosep]
    \item\label{it:rc-cnf} in polynomial space and time
      $2^{O(n\log\log n/\sqrt{\log n})}(m+nW)^{O(1)}$ if $\Gamma$ is a 3-CNF
      formula with $m$ clauses;
    \item\label{it:rc-sparse} in time $2^{O(n/\sqrt{\log(2+n)})}(nW)^{O(1)}$
      if every constraint of $\Gamma$ is a clause or an at-most-one
      constraint, and $\Gamma$ has at most $An$ literal occurrences.
  \end{enumerate}
\end{theorem}

Part~\ref{it:rc-cnf} is \cite[Corollary~49(a) and
Proposition~69(b)]{Gaspers2026ringcsp}. Part~\ref{it:rc-sparse} is
\cite[Corollary~49(b)]{Gaspers2026ringcsp}, whose proof also covers
at-most-one constraints, since they too have bond dimension~$2$
\cite[Remark~39]{Gaspers2026ringcsp}.
For the running-time calculations, write $s(n)=\sqrt{\log_2(n+2)}$. The
algorithms of \cref{sec:pd,sec:afd} use \cref{thm:ringcsp}\ref{it:rc-sparse} with $b\le3$ and an
absolute $A$, so a single algorithm with a single absolute constant $c$
computes all numbers $N_v(\Gamma)$ in time $2^{cn/s(n)}(nW)^{c}$, and
$n/s(n)$ is non-decreasing in $n$. If $\Gamma$ is satisfiable, a
satisfying assignment with a given value of $v$ is found by fixing the
variables one at a time by unit clauses and keeping a restriction whose
count is non-zero, with $n$ further calls on instances with at most
$(A+1)n$ literal occurrences.

\paragraph{Feedback vertex sets.}

\begin{theorem}[{\cite[Theorem 1]{Wu2026fvscount}}]\label{thm:wuwang}
  Given a simple graph on $n$ vertices and a set $P$ of vertices that must
  be retained, a minimum feedback vertex set disjoint from $P$ can be
  found deterministically in polynomial space and time
  $\poly(n)\,2^{O(g(n))}$, where $g(n)=n(\log\log n)^{2}/\sqrt{\log n}$.
\end{theorem}

\paragraph{Sparsification.} We use the sparsification of Kundu et al.,
which adapts that of Lokshtanov, Saurabh and Xue \cite{LokshtanovSX26},
for rank three. Its frequency bound is
$T_3(\varepsilon)=1+((6/\varepsilon)^{4}+(6/\varepsilon)^{8})/12\le(6/\varepsilon)^{8}$,
since $6/\varepsilon\ge24$ \cite[Corollary~6.2]{Kundu2026aftereth}.

\begin{theorem}[{\cite[Theorem~6.1 and Corollary~6.2]{Kundu2026aftereth}}]\label{thm:sparsify}
  There is a deterministic algorithm that, given a family $\cF$ of sets of
  size at most three over a ground set $U$, an integer $h\ge0$ and
  $\varepsilon=2^{-j}$ with an integer $j\ge2$, outputs at most
  $2^{\varepsilon h}$ families $\cF_1,\cF_2,\dots$ over $U$ in time
  $2^{\varepsilon h}(|\cF|+|U|+\log h+j)^{O(1)}$, where the exponent does
  not depend on $\varepsilon$, such that
  \begin{enumerate}[label=(S\arabic*),nosep]
    \item\label{s:freq} every $\cF_i$ has sets of size at most three, and
      every element of $U$ lies in at most $\Delta(\varepsilon)\le
      (6/\varepsilon)^{8}$ sets of $\cF_i$;
    \item\label{s:keep} every $X\subseteq U$ with $|X|\le h$ that meets every set of
      $\cF$ meets every set of some $\cF_i$;
    \item\label{s:sound} every $X\subseteq U$, of any size, that meets every
      set of some $\cF_i$ meets every set of $\cF$;
    \item\label{s:sub} every set of every $\cF_i$ is a subset of a set of $\cF$.
  \end{enumerate}
\end{theorem}

\paragraph{Iterative compression.} We use iterative compression
\cite{ReedSV04,GuoGHNW06} in the following form; see
\cite[Section 4.3]{CyganFKLMPPS15}.

\begin{lemma}\label[lemma]{lem:itercomp}
  Let $\Pi$ contain the empty graph and be closed under induced subgraphs,
  with membership decidable
  in polynomial time. Suppose a randomized procedure, given $G$ and
  $A_0\subseteq V(G)$ with $|A_0|=k+1$ and $G-A_0\in\Pi$, outputs either
  a solution of size at most $k$ or NO, and outputs a solution with
  probability at least $1-1/(3n)$ whenever one exists. Then $\Pi$-Deletion
  is solved by at most $n$ calls to the procedure and polynomial work,
  with answer NO on every no-instance and a solution with probability at
  least $2/3$ on every yes-instance. If the procedure is deterministic
  and correct, so is the algorithm.
\end{lemma}

\begin{proof}
  Order the vertices $v_1,\dots,v_n$ and let $G_i=G[\{v_1,\dots,v_i\}]$.
  If $k\ge n$, output $V(G)$. Start with $S_k=V(G_k)$. Given a solution
  $S_i$ of $G_i$, put $A_0=S_i\cup\{v_{i+1}\}$, so $G_{i+1}-A_0=G_i-S_i\in
  \Pi$. If $|A_0|\le k$, let $S_{i+1}=A_0$; otherwise call the procedure
  on $(G_{i+1},A_0)$ and stop with NO if it answers NO. Every $S_i$ is a
  solution of $G_i$, so the answer on a no-instance is NO. If $G$ has a
  solution $S$, then $S\cap V(G_{i})$ is a solution of $G_{i}$, so each of the
  fewer than $n$ calls is on a yes-instance and fails with probability at
  most $1/(3n)$.
\end{proof}

\section{Deterministic Feedback Vertex Set}\label{sec:fvs}

An instance of \emph{Disjoint Feedback Vertex Set} is $(G,X,k')$ where
$G$ is a simple graph, $X\subseteq V(G)$ is a set of undeletable
vertices and $V(G)\setminus X$ induces a forest. A solution is a set
$S\subseteq V(G)\setminus X$ with $|S|\le k'$ such that $G-S$ is a
forest.

\begin{theorem}[{\cite[Theorem~2.6]{CaoCL15}}]\label{thm:ccl}
  There is a polynomial-time algorithm that, given an instance $(G,X,k')$
  of Disjoint Feedback Vertex Set with $k'\ge1$ and $|X|=k'+1$, either correctly
  reports that it has no solution or produces an equivalent instance
  $(G',X,k'')$ with $k''\le k'$ in which $G'$ is simple and has at most
  $4k''$ vertices.
\end{theorem}

The reduction rules of the kernel delete vertices, put vertices into
the solution or smoothen vertices of degree two outside $X$, so a
solution of the kernel lifts to one of the original instance in
polynomial time.

\begin{corollary}\label[corollary]{thm:fvs}
  Feedback Vertex Set can be solved deterministically in polynomial space
  and time $2^{k}\cdot2^{O(g(k))}|I|^{O(1)}$ with
  $g(k)=k(\log\log k)^{2}/\sqrt{\log k}$.
\end{corollary}

\begin{proof}
  Loops force their vertices into the solution, and subdividing all
  but one edge of each parallel class changes neither the solutions'
  sizes nor $k$, so we may assume $G$ is simple.
  Apply \cref{lem:itercomp} with a deterministic compression step. Given
  a feedback vertex set $A_0$ of size $k+1$, for every $Y\subseteq A_0$
  with $|Y|\le k$, the instance $(G-Y,A_0\setminus Y,k-|Y|)$ of Disjoint
  Feedback Vertex Set has $|A_0\setminus Y|=k-|Y|+1$. If $|Y|=k$, its
  only possible solution is $\emptyset$: return $Y$ if $G-Y$ is a forest,
  and go to the next guess otherwise. If $|Y|<k$, reduce the instance by
  \cref{thm:ccl}; if this reports no solution, go to the next guess.
  Otherwise call \cref{thm:wuwang} on the kernel with the
  vertices of $A_0\setminus Y$ pinned as retained, to find a minimum
  solution of the kernel. If its size is at most $k''$, lift it to a
  solution $S'$ of $(G-Y,A_0\setminus Y,k-|Y|)$ and return $S'\cup Y$. A
  solution $S$ with $|S|\le k$ is found for $Y=S\cap A_0$. The kernel has
  at most $4k$ vertices, so each call takes $2^{O(g(k))}|I|^{O(1)}$ time,
  and there are at most $2^{k+1}$ guesses per compression.
\end{proof}

\section{Pseudoforest Deletion}\label{sec:pd}

The algorithm is a compression step for \cref{lem:itercomp}: given a
set $A_0$ of $k+1$ vertices with $G-A_0\in\Pi_1$, it either finds a
solution or reduces the instance to few small ones. A randomized
structural trial (\cref{prop:pd-trial}) first moves vertices of an
unknown solution $S_0$ from $A_0$ into a set $D$. As long as many
disjoint connected pieces of the pseudoforest send at least $q$ edges
each into $A_0$ (\cref{lem:marking}), an attachment edge chosen at
random has its end in $A_0$ inside $S_0$ with probability at least
$1-3/q$ (\cref{lem:sampling}). When the trial stops, a set $B$ of
$O(kq)$ vertices remains such that each component of the rest is a
pseudoforest with at most $2q+2$ edges to $B$. Shortening
(\cref{lem:shortening}) bounds the size of each such component in
terms of $q$. How a solution meets $B$ and the components is then
recorded by a family of sets of size at most three (\cref{lem:family}),
and its solution-preserving sparsification (\cref{thm:sparsify}) gives
$2^{O(k/q)}$ branches, each with $O(kq^{18})$ vertices and edges. Each
branch is decided by one count of \cref{thm:ringcsp}, applied to the
orientation encoding of \cref{lem:pd-cnf}.

Throughout this section $q\ge32$ is a power of two, which trades the
probability of a sampling step against the size of the final instances.
Marking and shortening are stated for $\Pi_r$ with any $r\ge0$, and the
hitting-set family for $\Pi_r$ with $r\ge1$ and for forests; we use
$r=1$ here and forests in \cref{sec:afd}.

\subsection{Marking}

Let $H$ be a multigraph, $A\subseteq V(H)$ and $F=H-A\in\Pi_r$. For
$X\subseteq V(F)$ let $\att(X)=|E_H(X,A)|$.

\begin{lemma}[marking]\label[lemma]{lem:marking}
  In polynomial time, with an exponent independent of $q$, one can compute
  pairwise disjoint sets $W_1,\dots,W_m\subseteq V(F)$ and a set $Z\subseteq
  V(F)$ such that (i)~each $F[W_i]$ is connected and $\att(W_i)\ge q$;
  (ii)~$|Z|\le2m$; and (iii)~every component $T$ of $F-Z$ has
  $\att(T)\le(r+1)(q-1)$ and $|E_F(T,Z)|\le2r+2$.
\end{lemma}

\begin{proof}
  Let $F_0$ be a spanning forest of $F$ with rooted trees; the other
  edges of $F$ are \emph{extra}, and a component $C$ of $F$ has
  $\ex(C)\le r$ of them. Process the vertices in order of non-increasing
  depth with $Z_0=\emptyset$. When $v$ is processed, let $C(v)$ be the
  set of vertices reached from $v$ by descending in $F_0$ through
  vertices not in $Z_0$; if $\att(C(v))\ge q$, record $C(v)$ as a witness
  and add $v$ to $Z_0$. The witnesses are connected, and disjoint: if
  $v'$ is a proper ancestor of $v$, then $v\in Z_0$ when $v'$ is
  processed, so the witness of $v'$ avoids the subtree of $v$. A
  component $K$ of $F_0-Z_0$ with top vertex $t$ equals $C(t)$ at the
  time $t$ was processed, and $t\notin Z_0$, so $\att(K)\le q-1$.

  Let $Z$ be the closure of $Z_0$ under least common ancestors in each
  tree; it adds fewer vertices than it closes, so $|Z|\le2m$. A component
  $K$ of $F_0-Z$ has at most one $F_0$-edge to $Z$ upwards, and at most
  one downwards: if $x_1,x_2\in K$ had children $z_1\ne z_2$ in $Z$, then
  neither $z_i$ is an ancestor of the other (the tree path between $x_1$
  and $x_2$ lies in $K$), so $\mathrm{lca}(z_1,z_2)$ lies on that path and
  in $K$, contradicting the closure. A component $T$ of $F-Z$ in a
  component $C$ of $F$ is the union of $j$ components of $F_0-Z$ joined
  by the $x$ extra edges inside $T$, so $j\le x+1$; if $x'$ extra edges
  join $T$ to $Z$, then $x+x'\le r$. Hence $\att(T)\le j(q-1)\le
  (r+1)(q-1)$ and $|E_F(T,Z)|\le 2j+x'\le2r+2$.
\end{proof}

\subsection{Witness sampling}

\begin{lemma}[sampling]\label[lemma]{lem:sampling}
  Let $A\subseteq V(H)$ and let $W_1,\dots,W_m\subseteq V(H)\setminus A$
  be pairwise disjoint with $H[W_i]$ connected and $a_i=|E_H(W_i,A)|\ge
  q$. Let $S\subseteq V(H)$, $J=\{i:W_i\cap S=\emptyset\}$ and
  $b_i=|E_H(W_i,A\setminus S)|$. Then
  \[\textstyle\sum_{i\in J}b_i\le |J|+|A\setminus S|+\ex(H-S),\]
  and if $H-S\in\Pi_1$, then $\sum_{i\in J}b_i\le|J|+|A\setminus S|$. Let
  $|S|\le k$ and let $\ell'=0$ if $H-S\in\Pi_1$ and $\ell'=\ex(H-S)$
  otherwise. If $m>q(k+|A|+\ell')$, then choosing $i\in[m]$ and then an
  edge of $E_H(W_i,A)$ uniformly at random gives an edge whose end in $A$
  lies in $S$ with probability greater than $1-3/q$.
\end{lemma}

\begin{proof}
  In $H-S$, take the sets $W_i$ ($i\in J$), which are still connected, and
  $A\setminus S$, with the edges inside the $W_i$ and the edges of
  $E_H(W_i,A\setminus S)$. Contract a spanning tree of each $W_i$ and
  delete all loops. By \ref{f:del} and \ref{f:keep}, the result
  $K$ is a multigraph with $|J|+|A\setminus S|$ vertices,
  $\sum_{i\in J}b_i$ edges and $\ex(K)\le\ex(H-S)$, and $K\in\Pi_1$ if
  $H-S\in\Pi_1$. \Cref{f:count} gives both inequalities. The witnesses
  meeting $S$ are disjoint, so $m-|J|\le k$, and the sampled end lies
  outside $S$ with probability at most
  \[\frac{m-|J|}{m}+\frac1m\sum_{i\in J}\frac{b_i}{a_i}\le\frac km+
  \frac{m+|A|+\ell'}{mq}<\frac2q+\frac1{q^{2}}<\frac3q.\qedhere\]
\end{proof}

\paragraph{The structural trial.} The input is $G$, a set $A_0$ with
$|A_0|=k+1$ and $G-A_0\in\Pi_1$, and $q$. Keep $D\subseteq A_0$,
initially empty, and write $H=G-D$, $A_D=A_0\setminus D$ and $\ell=k-|D|$;
the graph $F=G-A_0$ does not change. Repeat:
\begin{enumerate}[nosep]
  \item if $\ell=0$, return $D$ if $H\in\Pi_1$ and fail otherwise;
  \item apply \cref{lem:marking} to $(H,A_D)$ with $r=1$;
  \item if $m>q(k+|A_D|)$, sample an edge as in \cref{lem:sampling}, add
    its end in $A_D$ to $D$ and repeat;
  \item otherwise return $(D,H,B,\ell)$ with $B=A_D\cup Z$.
\end{enumerate}

\begin{proposition}\label[proposition]{prop:pd-trial}
  The trial runs in polynomial time. Every returned tuple has $|B|\le
  7kq$, $H-B\in\Pi_1$, and $|E_H(T,B)|\le2q+2$ for every component $T$ of
  $H-B$. For every solution $S_0$ of $G$ with $|S_0|\le k$, with
  probability at least $e^{-6k/q}$ the trial returns a solution of size at
  most $k$ or a tuple with $D\subseteq S_0$.
\end{proposition}

\begin{proof}
  At the stop, $m\le q(2k+1)$, so $|B|\le k+1+2q(2k+1)\le7kq$, and the
  attachment bound is \cref{lem:marking}(iii) with $r=1$. While $D\subseteq
  S_0$, the set $S_0\setminus D$ is a solution of $H$ of size at most $k$,
  so each sampled vertex lies in $S_0$ with probability at least $1-3/q$.
  There are at most $k$ steps, and $(1-3/q)^{k}\ge e^{-6k/q}$. If $\ell$
  reaches $0$ on this event, then $D=S_0$.
\end{proof}

\subsection{Shortening}

Let $B\subseteq V(H)$ with $H-B\in\Pi_r$. The components of $H-B$ are
\emph{outside components} and their edges to $B$ are \emph{attachment
edges}. Apply exhaustively:
\begin{enumerate}[label=(R\arabic*),nosep]
  \item delete a vertex $v\notin B$ of degree at most one;
  \item delete an outside component without attachment edges;
  \item if $u\ne v$ are outside $B$, have degree exactly two, have no
    loops and no neighbours in $B$, and are joined by exactly one edge,
    contract that edge.
\end{enumerate}
Let $\hat H$ be the result; vertices keep their names.

\begin{lemma}[shortening]\label[lemma]{lem:shortening}
  Let $r\ge0$, $B\subseteq V(H)$ with $H-B\in\Pi_r$, and let $\hat H$ be
  obtained by applying (R1)--(R3) exhaustively. Then:
  \begin{enumerate}[label=(\alph*),nosep]
    \item $\hat H-B\in\Pi_r$, and each outside component of $\hat H$ has
      at most as many attachment edges as some outside component of $H$.
    \item If $S\subseteq V(\hat H)$ and $\hat H-S\in\Pi_r$, then $H-S\in
      \Pi_r$. If $H-B$ is a forest, then $\ex(H-S)=\ex(\hat H-S)$ for every
      $S\subseteq V(\hat H)$.
    \item For every $S\subseteq V(H)$ there is $\hat S\subseteq V(\hat H)$
      with $|\hat S|\le|S|$ such that $\hat H-\hat S\in\Pi_r$ if $H-S\in
      \Pi_r$, and $\ex(\hat H-\hat S)\le\ex(H-S)$.
    \item An outside component of $\hat H$ with $p$ attachment edges and
      excess $e$ has $p\ge1$ and at most $\max(1,4p+5e-5)$ vertices.
  \end{enumerate}
\end{lemma}

\begin{proof}
  It suffices to treat one application. For (R1), $H-S$ is $\hat H-S$
  plus a vertex of degree at most one, and $\hat S=S\setminus\{v\}$ works.
  For (R2), the deleted component $T$ lies in $\Pi_r$ (a tree if $H-B$ is a
  forest) and is a component of $H$; take $\hat S=S\setminus V(T)$. For
  (R3), let $w$ be the other neighbour of $v$; since $uv$ is a single
  edge, $w\ne u$ and no loop arises. For (b): if $u,w\notin S$, then
  $H-S$ is $\hat H-S$ with $uw$ subdivided; if $u\notin S\ni w$, it is
  $\hat H-S$ plus a pendant vertex; if $u\in S$, it is $\hat H-S$ plus a
  vertex of degree at most one. For (c): if $u,v\notin S$, take $\hat S=S$,
  and $\hat H-S=(H-S)/uv$; if $v\in S$, take
  $\hat S=S\setminus\{v\}\cup\{u\}$, and $\hat H-\hat S=H-(S\cup\{u\})$; if
  $u\in S\not\ni v$, take $\hat S=S$, and $\hat H-S=(H-S)-v$. In every
  case \ref{f:del} and \ref{f:keep} give the claims, and (a) holds since
  contraction keeps excess and attachment edges are untouched.

  For (d), let $T'$ have $n'\ge2$ vertices and let $P$ be its vertices
  with a neighbour in $B$, so $|P|\le p$, and $p\ge1$ by (R2). Inside
  $T'$, vertices outside $P$ have degree at least two by (R1), and
  $\sum_{v}(d(v)-2)=2e-2$, so at most $2e-2+p$ vertices outside $P$ have
  degree at least three. Let $R$ be $P$ together with them; $|R|\le
  2p+2e-2$. The other vertices have degree two and no neighbour in $B$;
  they have no loop and are not joined by a double edge (this would be a
  whole component without attachments) or by a single edge (R3). So they
  are pairwise non-adjacent, and suppressing them gives a connected
  multigraph on $R$ with $|R|-1+e$ edges, each suppressed vertex on a
  distinct edge. Hence $n'\le2|R|-1+e\le4p+5e-5$.
\end{proof}

For pseudoforests, \cref{prop:pd-trial} and (d) give outside
components with at most $2q+2$ attachment edges and at most $8q+8$
vertices and edges.

\subsection{The hitting-set family}

Let $r\ge1$ and $B\subseteq V(G)$ with $G-B\in\Pi_r$ (so the forest case
$G-B\in\Pi_0$ is included). For an outside component $T$
and $u\in B$ let $\mult(u,T)=|E_G(\{u\},T)|$ and $N_B(T)=\{u:\mult(u,T)
\ge1\}$. A \emph{core edge} is an edge occurrence with both ends in $B$.
Take a symbol $x_v$ for each $v\in B$, a flag $z_T$ for each outside
component and a flag $a_e$ for each core edge, and let $\cF(G,B)$
consist of
\begin{enumerate}[label=(C\arabic*),nosep]
  \item $\{x_u,x_v,z_T\}$ for distinct $u,v\in N_B(T)$;
  \item $\{x_u,z_T\}$ for $u\in N_B(T)$ with $\mult(u,T)\ge2$ or
    $\ex(T)\ge1$;
  \item $\{x_u,x_v,a_e\}$ for a core edge $e=uv$ (and $\{x_u,a_e\}$ for a
    loop).
\end{enumerate}
Every set has at most three elements and exactly one flag. For forests
only the first condition in (C2) occurs; for pseudoforests the second
excludes a component with a cycle hanging from a surviving vertex by a
single edge. For $S\subseteq V(G)$ let $\alpha_T(S)=\sum_{u\in
B\setminus S}\mult(u,T)$. Call $T$ \emph{hit} if it meets $S$, and
\emph{active} if it does not and $\alpha_T(S)\ge2$, or $\ex(T)\ge1$ and
$\alpha_T(S)\ge1$. Let
\[X_S=\{x_v:v\in S\cap B\}\cup\{z_T:T\text{ hit or active}\}\cup
\{a_e:e\text{ a core edge with no end in }S\}.\]

\begin{lemma}[family]\label[lemma]{lem:family}
  Let $r\ge1$, $B\subseteq V(G)$ with $G-B\in\Pi_r$, and let $X_S$ be as
  above for every $S\subseteq V(G)$. Then:
  \begin{enumerate}[label=(\alph*),nosep]
    \item For every $S$, $X_S$ meets every set of $\cF(G,B)$. If $G-S\in
      \Pi_r$, then $|X_S|\le|S|+r|B\setminus S|$ (this needs $r\ge1$). If $G-B$ is a forest, then
      $|X_S|\le|S|+|B\setminus S|+\ex(G-S)$.
    \item Let every set of $\cF'$ be a subset of a set of $\cF(G,B)$. Let
      $G'$ consist of $B$, the outside components and core edges whose flags
      occur in $\cF'$, and the attachment edges of these components; let $\cQ'$
      be the sets of $\cF'$ without a flag, read as sets of vertices of $B$.
      Then the number of components and core edges kept in $G'$, plus
      $|\cQ'|$, is at most $|\cF'|$; and if $X_S$ meets every set of $\cF'$,
      then $S'=S\cap V(G')$ meets every set of $\cQ'$ and $G'-S'$ is a
      subgraph of $G-S$.
    \item Suppose in addition that every set meeting all sets of $\cF'$
      meets all sets of $\cF(G,B)$, and let $S'\subseteq V(G')$ meet every set
      of $\cQ'$. If $G'-S'\in\Pi_r$, then $G-S'\in\Pi_r$. If $G-B$ is a
      forest, then $\ex(G-S')=\ex(G'-S')$.
  \end{enumerate}
\end{lemma}

\begin{proof}
  (a) If $T$ is not hit, a set of type (C1) not met through its symbols
  gives $\alpha_T(S)\ge2$, and one of type (C2) gives $\alpha_T(S)\ge
  \mult(u,T)$ with $\mult(u,T)\ge2$ or $\ex(T)\ge1$; either way $T$ is
  active. Type (C3) is met by $a_e$. The symbols of $S\cap B$ and the
  flags of hit components number at most $|S|$, as hit components are
  disjoint. Let $t$ be the number of active components, $e_S$ the number
  of core edges with no end in $S$ and $r_0=|B\setminus S|$. Contract a
  spanning tree of each active component in the subgraph of $G-S$ formed
  by $B\setminus S$ and the active components. The result $K$ has
  $r_0+t$ vertices and at least $e_S+2t$ edges, since each active $T$
  contributes $\alpha_T(S)$ attachment edges and $\ex(T)$ loops with sum
  at least two. Every component of $K$ contains a vertex of $B\setminus
  S$, so $c(K)\le r_0$. If $G-S\in\Pi_r$ then $K\in\Pi_r$ and
  \ref{f:count} gives $e_S+2t\le r_0+t+(r-1)r_0$. If $G-B$ is a forest,
  \ref{f:count} and $\ex(K)\le\ex(G-S)$ give $e_S+2t\le r_0+t+\ex(G-S)$.

  (b) A set of $\cF'$ containing a given flag has no other flag, so
  distinct flags get distinct sets outside $\cQ'$. A set of $\cQ'$ is met
  by some $x_v\in X_S$ with $v\in S\cap B\subseteq S'$.

  (c) Let $X$ consist of $x_v$ for $v\in S'\cap B$ and all flags occurring
  in $\cF'$. It meets every set of $\cF'$, so every set of $\cF(G,B)$;
  note that $|X|$ is not bounded. An omitted core edge has its flag
  outside $X$, so by (C3) it has an end in $S'$. An omitted component
  $T$ is disjoint from $S'$ and its flag is outside $X$, so by (C1) at most
  one $u\in N_B(T)$ survives, and if it does then by (C2) $T$ is a tree
  joined to the rest by a single edge. So $G-S'$ arises from $G'-S'$ by
  adding trees with at most one edge to the rest, or whole components of
  $G-B$, and \ref{f:keep} gives both claims.
\end{proof}

\subsection{Encoding pseudoforests}

\begin{lemma}\label[lemma]{lem:orientation}
  A multigraph is a pseudoforest if and only if its edges can be oriented
  so that every vertex has out-degree at most one, a loop being an
  out-edge of its vertex.
\end{lemma}

\begin{proof}
  With such an orientation, each component $C$ has $|E(C)|\le|V(C)|$.
  Conversely, orient a tree towards a root, and a unicyclic component
  around its cycle and towards it elsewhere.
\end{proof}

\begin{lemma}\label[lemma]{lem:pd-cnf}
  Given a multigraph $J$ and a family $\cQ$ of sets of at most two
  vertices, one can build in polynomial time a set $\Gamma$ of clauses and
  at-most-one constraints, with a variable $d_v$ for each vertex, at most
  $3(|V(J)|+|E(J)|)$ variables and at most $8(|V(J)|+|E(J)|)+2|\cQ|$ literal
  occurrences, such that the sets $\{v:d_v=1\}$ over the satisfying
  assignments are exactly the sets $S$ that meet every set of $\cQ$ and
  have $J-S\in\Pi_1$.
\end{lemma}

\begin{proof}
  For each non-loop edge occurrence $e=uv$ add variables $t_{e,u},t_{e,v},
  z_e$ and the clauses $d_u\vee d_v\vee z_e$ and $\neg z_e\vee t_{e,u}\vee
  t_{e,v}$: a surviving edge is oriented out of an end. For each vertex
  $v$, add the at-most-one constraint on the out-literals of $v$: the
  $t_{e,v}$ and one copy of $\neg d_v$ per loop at $v$. Add
  $\bigvee_{v\in Q}d_v$ for $Q\in\cQ$. A satisfying assignment orients
  every edge of $J-S$ with out-degree at most one, so $J-S\in\Pi_1$ by
  \cref{lem:orientation}; conversely an orientation of $J-S$ gives a
  satisfying assignment.
\end{proof}

\subsection{Proof of the theorem}

\begin{theorem}\label{thm:pd}
  Pseudoforest Deletion has a randomized algorithm with one-sided error
  running in time $2^{O(k/s(k)^{1/19})}|I|^{O(1)}=2^{O(k/(\log
  k)^{1/38})}|I|^{O(1)}$.
\end{theorem}

\begin{proof}
  Let $q$ be the largest power of two with $q\ge32$ and $q^{19}\le s(k)$,
  or $q=32$ if there is none; let $\varepsilon=q^{-2}$,
  $\Delta=6^{8}q^{16}$, $m^{*}=7kq+152\cdot6^{8}kq^{18}$ and
  $n^{*}=3m^{*}+2\Delta\cdot8kq$. We give the compression
  step of \cref{lem:itercomp}. Given $A_0$, run
  $\tau=\lceil e^{6k/q}\ln(3n)\rceil$ independent trials, each as follows.

  Run the structural trial; return $D$ if it returns a solution. Otherwise
  shorten $H$ to $\hat H$, let $\cF=\cF(\hat H,B)$ and
  $h=\ell+|B|\le8kq$, and run \cref{thm:sparsify}; discard every output
  family with more than $\Delta h$ sets. For each remaining family $\cF_i$
  form $(G_i,\cQ_i)$ as in \cref{lem:family}(b), build $\Gamma_i$ by
  \cref{lem:pd-cnf}, and add new variables fixed to $0$ by unit clauses
  up to $n^{*}$ variables in total; this leaves every number
  $N_v(\Gamma_i)$ unchanged. Compute the numbers $N_j(\Gamma_i)$ of \cref{thm:ringcsp} for the
  single linear form $\sum_vd_v$ ($b=W=1$). If $N_j(\Gamma_i)>0$ for some
  $j\le\ell$, find a satisfying assignment with $\sum_vd_v=j$, let
  $S_i=\{v:d_v=1\}$, and return $S_i\cup D$ after verifying that it is a
  solution of $G$.

  \emph{Sizes.} There are at most $2^{\varepsilon h}\le2^{8k/q}$ branches.
  By \cref{lem:family}(b), $G_i$ keeps at most $\Delta h$ outside components
  and core edges in total, each component contributing at most $19q$ to
  $|V|+|E|$ after shortening, and $|\cQ_i|\le\Delta h$. So
  $|V(G_i)|+|E(G_i)|\le m^{*}$, and $\Gamma_i$ has $n^{*}$ variables and at
  most $8m^{*}+2\Delta h+n^{*}\le4n^{*}$ literal occurrences.

  \emph{Correctness.} Only verified solutions are returned. If $S_0$ is a
  solution, then with probability at least $e^{-6k/q}$ the trial returns a
  solution or a tuple with $D\subseteq S_0$. In the latter case
  $S_0\setminus D$ is a solution of $H$ of size at most $\ell$;
  \cref{lem:shortening}(c) gives a solution $\hat S$ of $\hat H$; by
  \cref{lem:family}(a), $X_{\hat S}$ meets $\cF$ and $|X_{\hat S}|\le h$;
  by \ref{s:keep} it meets some $\cF_i$, which has at most $\Delta h$ sets
  by \ref{s:freq} and is kept; and by \cref{lem:family}(b) and
  \cref{lem:pd-cnf}, $\hat S\cap V(G_i)$ gives a satisfying assignment of
  $\Gamma_i$ with $\sum_vd_v\le\ell$. Conversely, such an assignment gives
  a solution of $G$ by \ref{s:sound}, \ref{s:sub}, \cref{lem:family}(c)
  and \cref{lem:shortening}(b). So all $\tau$ trials fail with probability
  at most $1/(3n)$.

  \emph{Time.} Each trial makes at most $2^{8k/q}(n^{*}+1)$ calls to
  \cref{thm:ringcsp}, each in time $2^{cn^{*}/s(n^{*})}|I|^{O(1)}$, which is at most
  $2^{cn^{*}/s(k)}|I|^{O(1)}$ since $n^{*}\ge k$. The total is
  $|I|^{O(1)}2^{17k/q+cn^{*}/s(k)}$ with $n^{*}=O(kq^{18})$. If $s(k)\ge32^{19}$ then
  $q^{19}\le s(k)<(2q)^{19}$ and the exponent is $O(k/s(k)^{1/19})$;
  otherwise $k/s(k)^{1/19}=\Omega(k)$.
\end{proof}

\section{Almost Forest Deletion}\label{sec:afd}

Let $\kappa=k+\ell$. The algorithm follows \cref{sec:pd}, with two
changes. First, instead of iterative compression, which would leave
outside components with cycles, a forest modulator $A_0$ with at most
$2\kappa$ vertices comes from the 2-approximation for Feedback Vertex
Set. The structural trial,
shortening and sparsification of \cref{sec:pd}, with forests in place
of pseudoforests, then give $2^{O(\kappa/q)}$ branches with
$O(\kappa q^{18})$ vertices and edges each, and in each branch the
excess of the remaining graph equals its excess in $G$. Second, a
global bound on the excess has no orientation encoding. Each branch is
therefore decided by Cut\&Count: \cref{lem:markers} turns ``excess at
most $j$'' into the existence of a marker set of prescribed size that
meets every component, and \cref{lem:afd-count} counts these marker
sets modulo $2$, by size and by an isolating weight, both as exponents
of indeterminates in \cref{thm:ringcsp}.

If $\ex(G)\le\ell$, output $\emptyset$; if $k\ge n$,
output $V(G)$; if $k=0$, output NO. Afterwards $\kappa<2|I|$.

\paragraph{Forest modulator.} A yes-instance has a feedback vertex set of
size at most $\kappa$: add to a solution one end of each of $\ell$ edges
whose removal leaves a forest. Put the vertices with loops into $A_0$,
subdivide every edge of a parallel class in the rest, run the
2-approximation of Bafna, Berman and Fujito \cite{BafnaBF99}, and
replace each subdivision vertex by an end of its edge. If $|A_0|>2\kappa$,
answer NO; if $|A_0|\le k$, output $A_0$. Otherwise $k<|A_0|\le2\kappa$ and
$G-A_0$ is a forest.

\paragraph{The structural trial} is as in \cref{sec:pd}, with
\cref{lem:marking} at $r=0$, the threshold $m>q(k+|A_D|+\ell)$, and the
test $\ex(H)\le\ell$ in step 1. As in \cref{prop:pd-trial}, using
\cref{lem:sampling} with $\ell'=\ex(H-S)\le\ell$, every returned tuple has
$|B|\le7q\kappa$, $H-B$ a forest and at most $q+1$ attachment edges per
outside tree, and for every solution $S_0$ the trial returns a solution
or a tuple with $D\subseteq S_0$ with probability at least $e^{-6k/q}$.
After shortening (\cref{lem:shortening}(d) with $e=0$), each outside tree
contributes at most $9q$ to $|V|+|E|$.

\paragraph{Branches.} With $h=k'+|B|+\ell\le8q\kappa$, $\varepsilon=q^{-2}$
and $\Delta=6^{8}q^{16}$, \cref{thm:sparsify} and \cref{lem:family}
(forest case) give at most $2^{8\kappa/q}$ branches $(J_i,\cQ_i,k')$ with
$|V(J_i)|+|E(J_i)|\le\sigma\kappa q^{18}$ for $\sigma=7+72\cdot6^{8}$,
such that for every $S_i\subseteq V(J_i)$ meeting $\cQ_i$ we have
$\ex(G-(S_i\cup D))=\ex(J_i-S_i)$, and some branch has a solution if
$G$ has one containing $D$. The proof is that of \cref{thm:pd}, using
the excess statements of \cref{lem:shortening,lem:family}; the
equalities are what preserves the budget $\ell$.

\subsection{Counting with a shifted equation}

We use Cut\&Count \cite{CyganNPPRW22} with markers.

\begin{lemma}\label[lemma]{lem:markers}
  Let $H$ be a multigraph and $j\ge0$. The number of pairs $(M,c)$ with
  $M\subseteq V(H)$, $c:V(H)\to\{0,1\}$ constant on every edge and equal to
  $1$ on $M$, and $|M|+|E(H)|=|V(H)|+j$, is congruent modulo $2$ to the
  number of sets $M$ of that size meeting every component of $H$. Such a
  set exists if and only if $\ex(H)\le j\le|E(H)|$.
\end{lemma}

\begin{proof}
  For fixed $M$ there are $2^{u}$ colourings, where $u$ is the number of
  components missing $M$, which is odd exactly when $u=0$. A set meeting
  every component of size $|V|-|E|+j=c(H)-\ex(H)+j$ exists exactly when
  $c(H)\le c(H)-\ex(H)+j\le|V(H)|$.
\end{proof}

Fix a branch $(J,\cQ,k')$ with $V=V(J)$; every set of $\cQ$ has at most
two vertices, since the sets of $\cF(G,B)$ have at most three elements,
one of them a flag (\cref{lem:family}(b)). Call $(X,M)$ with $M\subseteq
X\subseteq V$ \emph{admissible} if $|V\setminus X|\le k'$ and $V\setminus X$
meets every set of $\cQ$, and let $F_j$ be the set of admissible pairs
in which $M$ meets every component of $J[X]$ and $|M|+|E(J[X])|=|X|+j$.
By \cref{lem:markers}, every $(X,M)\in F_j$ has $\ex(J[X])\le j$; and if
the branch has a solution $S$, then $F_{j}\ne\emptyset$ for
$j=\ex(J-S)\le\min(\ell,|E(J)|)$. Give every vertex two weights
$w^{s}_v,w^{\mu}_v\in\{1,\dots,4|V|\}$ and let $w(X,M)=\sum_{v\in X}w^{s}_v+
\sum_{v\in M}w^{\mu}_v$. Since $(X,M)\mapsto X\times\{s\}\cup M\times\{\mu\}$
is injective, the isolation lemma \cite{MulmuleyVV87}, in the form of
Ta-Shma \cite{TaShma15}, applies to each non-empty $F_j$: if the weights
are independent and uniform, the minimum weight of a member of $F_j$ is
attained by exactly one member with probability at least
$(1-1/(4|V|))^{2|V|}\ge1/2$.

\begin{lemma}\label[lemma]{lem:afd-count}
  One can build in polynomial time a set $\Gamma$ of clauses on at most
  $3(|V|+|E|)$ variables with at most $13(|V|+|E|)+2|\cQ|$ literal
  occurrences, and three linear forms with coefficients in
  $\{0,\dots,4|V|\}$, such that for all $j,t\ge0$ the number
  $\sum_{a\ge|V|-k'}N_{(a,a+j,t)}(\Gamma)$ is congruent modulo $2$ to
  $|\{(X,M)\in F_j:w(X,M)=t\}|$. If that number is odd, $2|V|$ further
  calls to \cref{thm:ringcsp} produce a pair $(X,M)\in F_j$.
\end{lemma}

\begin{proof}
  Use variables $s_v$ (survival), $\mu_v$ (marker) and $c_v$ (colour) for
  each vertex, and $y_e\leftrightarrow s_u\wedge s_v$ for each non-loop
  edge $e=uv$ ($y_e\leftrightarrow s_v$ for a loop), by three clauses. Add
  $\mu_v\to s_v$, $c_v\to s_v$, $\mu_v\to c_v$, and
  $y_e\to(c_u\leftrightarrow c_v)$; and the clause
  $\bigvee_{v\in Q}\neg s_v$ for $Q\in\cQ$. The linear forms are
  $\sum_vs_v$, $\sum_v\mu_v+\sum_ey_e$ and
  $\sum_vw^{s}_vs_v+\sum_vw^{\mu}_v\mu_v$. Fix $s,\mu$, giving $(X,M)$. The
  indicators $y_e$ are determined, the three forms take the values $|X|$,
  $|M|+|E(J[X])|$ and $w(X,M)$, and the assignment extends exactly when
  $V\setminus X$ meets every set of $\cQ$; the colourings are then
  constant on the components of $J[X]$ and equal to $1$ on those meeting
  $M$, so there are $2^{u(X,M)}$ extensions, where $u(X,M)$ is the number of
  components missing $M$. The sum over $a=|X|\ge|V|-k'$ with second value
  $a+j$ and third value $t$ therefore counts the admissible pairs of the
  bin with multiplicity $2^{u(X,M)}$, and is congruent modulo $2$ to the
  number of those with $u(X,M)=0$, which is the claimed set. If the number
  is odd, fix $s_v,\mu_v$ one at a time by unit clauses, each time keeping
  a restriction with an odd number (the two numbers sum to an odd number).
  The final restriction gives $2^{u(X,M)}$, an odd number, so $u(X,M)=0$
  and $(X,M)\in F_j$.
\end{proof}

\begin{theorem}\label{thm:afd}
  Almost Forest Deletion has a randomized algorithm with one-sided error
  running in time $2^{O(\kappa/s(\kappa)^{1/19})}|I|^{O(1)}=
  2^{O(\kappa/(\log\kappa)^{1/38})}|I|^{O(1)}$, where $\kappa=k+\ell$.
\end{theorem}

\begin{proof}
  Let $q$ be the largest power of two with $q\ge32$ and $q^{19}\le
  s(\kappa)$, or $q=32$ if there is none, and let
  $n^{*}=3\sigma\kappa q^{18}+2\cdot6^{8}q^{16}\cdot8q\kappa$. Run
  $\lceil4e^{6k/q}\rceil$ trials. In each, compute the branches; for each
  branch, draw the weights, build $\Gamma$ by \cref{lem:afd-count}, add
  new variables fixed to $0$ by unit clauses up to $n^{*}$ variables in
  total, which keeps every number $N_v(\Gamma)$, and compute all numbers $N_v(\Gamma)$ by
  \cref{thm:ringcsp}. For the first pair $(j,t)$ with
  $j\le\min(\ell,|E(J)|)$ whose number in \cref{lem:afd-count} is odd,
  extract $(X,M)$, and return $(V\setminus X)\cup D$ after verifying it in
  $G$.

  Only verified solutions are returned. If $S_0$ is a solution, the trial
  reaches a feasible branch with probability at least $e^{-6k/q}$, some
  $F_{j}$ with $j\le\min(\ell,|E(J)|)$ is non-empty, and the weights
  isolate its minimum with probability at least $1/2$; the bin of the
  minimum then has an odd number. Hence the algorithm fails with
  probability at most $(1-e^{-6k/q}/2)^{4e^{6k/q}}\le e^{-2}<1/3$. Each
  $\Gamma$ has $n^{*}$ variables and at most $6n^{*}$ literal occurrences,
  and the weights are at most $4|V|=|I|^{O(1)}$, so each call takes
  $2^{cn^{*}/s(\kappa)}|I|^{O(1)}$ time. There are at most
  $2^{8\kappa/q}$ branches per trial and $2|V|+1$ calls per branch, so the
  total time is $|I|^{O(1)}2^{17\kappa/q+cn^{*}/s(\kappa)}$ with
  $n^{*}=O(\kappa q^{18})$, and the choice of $q$ makes the exponent
  $O(\kappa/s(\kappa)^{1/19})$ as in \cref{thm:pd}.
\end{proof}

\section{$r$-Path Vertex Cover}\label{sec:pvc}

\begin{theorem}\label{thm:pvc}
  $3$-Path Vertex Cover can be solved deterministically in polynomial
  space and time $2^{O(k\lambda(k))}n^{O(1)}$.
\end{theorem}

\begin{proof}
  Compute the kernel of Xiao and Kou \cite{XiaoK23}, an equivalent
  instance $(G',k')$ with $k'\le k$ and at most $5k'$ vertices, or an
  answer. Encode it by the 3-CNF formula with a variable $x_v$ per vertex
  and a clause $x_u\vee x_v\vee x_w$ for every path $uvw$.
  \Cref{thm:ringcsp}\ref{it:rc-cnf} with the linear form $\sum_vx_v$
  computes the number of solutions of each size, and a solution of size at
  most $k'$ is found by self-reduction.
\end{proof}

For $r\ge4$ no kernel with $O(k)$ vertices is known \cite{CervenyCS24},
and we use the $d$-Hitting Set algorithm of Kundu et al.

\begin{corollary}[of {\cite[Theorem~2.2]{Kundu2026aftereth}}]\label[corollary]{cor:rpvc}
  For every fixed $r$, $r$-Path Vertex Cover can be solved
  deterministically in time $2^{O_r(k\lambda(k)\log\log k)}n^{O(r)}$.
\end{corollary}

\begin{proof}
  The paths on $r$ vertices form an $r$-uniform hypergraph computable in
  $n^{O(r)}$ time, whose hitting sets of size at most $k$ are exactly the
  solutions. Apply the deterministic $d$-Hitting Set algorithm of
  \cite[Theorem~2.2 and Section~6.7]{Kundu2026aftereth} with $d=r$; with
  \cref{thm:sat} it runs in time
  $2^{O_d(k(\log\log k)^{2}/\sqrt{\log k})}|I|^{O(1)}$.
\end{proof}

\section{A barrier for the encoding step}\label{sec:barrier}

The steps of \cref{sec:pd} hold for $\Pi_r$ with any $r\ge1$
(\cref{lem:marking,lem:shortening,lem:family} are stated in that
  generality; the proof of \cref{lem:sampling} gives $\sum_{i\in J}b_i\le
  r(|J|+|A\setminus S|)$ and a success probability $1-(r+2)/q$; take
$h=\ell+r|B|$ and $q\ge2r+4$), so $r$-Pseudoforest
Deletion has a randomized compression into $2^{O(rk/q)}$ instances of size
$O(r^{2}kq^{18})$. What is missing is an encoding of ``$J-S\in\Pi_r$''
with $O(|V(J)|+|E(J)|)$ variables.

A \emph{local scheme} consists of a set of labels per vertex and per edge,
of bounded size, and constraints that each involve one vertex and its
incident edges; the scheme accepts $J$ if the number $N(J)$ of valid
labellings is non-zero, or non-zero modulo a prime $p$. Orientations
(\cref{lem:orientation}) and the colourings of \cref{lem:afd-count} are
such schemes; they are the parts of our formulas that certify
membership of $J-S$, for a fixed $S$. A scheme is \emph{sound} for a
class $\Pi$ if it accepts exactly the members of $\Pi$.

\begin{proposition}\label[proposition]{prop:cover}
  Let $p$ be a prime. A local scheme that is sound for a class $\Pi$
  accepts every $p$-fold cyclic cover of every member of $\Pi$, so $\Pi$
  is closed under $p$-fold cyclic covers. Forests and pseudoforests are
  closed under them; for $r\ge2$ the class $\Pi_r$, cactus graphs and
  graphs without even cycles are not.
\end{proposition}

\begin{proof}
  Let $\tilde J\to J$ be a $p$-fold cyclic cover. The deck group $\mathbb Z_p$ acts on the valid labellings of $\tilde J$,
  its fixed points are the pull-backs of valid labellings of $J$, and the
  other orbits have size $p$. So $N(\tilde J)\equiv N(J)\pmod p$ and
  $N(\tilde J)\ge N(J)$, and a scheme that accepts every member of a class
  accepts their $p$-fold cyclic covers too. A sound scheme therefore
  describes a class closed under such covers. Forests and pseudoforests
  are closed (a cover of a tree is a disjoint union of trees, and a cover
  of a unicyclic graph has components with one cycle each). The classes
  $\Pi_r$ with $r\ge2$, cactus graphs and graphs without even cycles are
  not: a connected cover of a graph of excess $r$ has excess $p(r-1)+1$, a
  triangle has a connected double cover $C_6$, and two triangles sharing a
  vertex have a connected double cover that is not a cactus.
\end{proof}

Encodings that are not local, such as ones carrying a global spanning
structure, are not ruled out.

\section{Conclusion}\label{sec:conclusion}

We list open questions.
\begin{itemize}[nosep]
  \item Is there a deterministic algorithm for Feedback Vertex Set with
    exponent $o(k)$? Each guess of \cref{thm:fvs} is solved in time
    $2^{o(k)}n^{O(1)}$, so only the guessing stands in the way.
  \item Are $r$-Pseudoforest Deletion for $r\ge2$, Cactus Vertex Deletion
    and Even Cycle Transversal subexponential? The compression exists;
    by \cref{prop:cover} the encoding must be non-local.
  \item Does $r$-Path Vertex Cover for $r\ge4$ have a kernel with $O(k)$
    vertices \cite{CervenyCS24}? With \cref{thm:ringcsp}\ref{it:rc-cnf} such a kernel would give
    the exponent $O(k\lambda(k))$ of \cref{thm:pvc}.
  \item The exponents of \cref{thm:pd,thm:afd} come from the frequency
    bound \ref{s:freq}. Can Pseudoforest Deletion be solved with exponent
    $O(k\lambda(k))$?
\end{itemize}

\section{Formalisation in Lean}\label{sec:lean}

Every result of this paper except \cref{prop:cover} is formalised in
Lean~4, including correctness, success probabilities and running times,
with the cited results as hypotheses. The only other parts that are not
formalised are the polynomial-space bounds of \cref{thm:fvs,thm:pvc},
since the cost model measures time only, and the polynomial running
times of the constructions in
\cref{lem:marking,lem:shortening,lem:family,lem:pd-cnf,lem:afd-count},
which are charged as polynomial bookkeeping where they are used.

The repository \url{https://github.com/serggasp/subexp-forest-deletion}
contains a formalisation in Lean~4 (v4.35.0, with Mathlib) of the
correctness and running-time proofs of our algorithms; its
\texttt{README.md} explains how to build it and maps every formalised
result to its Lean declaration. The formalised results are
\cref{lem:itercomp} (in the randomized form used by \cref{thm:pd}),
\cref{thm:fvs},
\cref{lem:marking,lem:sampling,prop:pd-trial,lem:shortening,lem:family,lem:orientation,lem:pd-cnf,lem:markers,lem:afd-count},
the structural trial of \cref{sec:afd}, \cref{thm:pd,thm:afd,thm:pvc}, and
\cref{cor:rpvc}. The isolation lemma is proved in Ta-Shma's form
\cite{TaShma15}, and the bound $1/2$ of \cref{sec:afd} follows from it by
Bernoulli's inequality.

Running times are stated in the query cost model of the Algolean
library \cite{Algolean}. Each cited algorithm is a query whose cost is
the bound of its citation, and the polynomial bookkeeping of our
algorithms is a query whose cost is a fixed polynomial in the input
size; the other operations are free. Randomness is modelled by a random tape
whose cells are independent and uniform, and the success probabilities
are proved for the uniform distribution on tapes. The cited results
(\cref{thm:ringcsp,thm:wuwang,thm:sparsify,thm:ccl}, the 2-approximation of
  Bafna, Berman and Fujito \cite{BafnaBF99} and the $d$-Hitting Set
algorithm used in \cref{cor:rpvc}) are hypotheses of the formal
theorems, and for each formal theorem the development
proves that its hypotheses can be satisfied; for \cref{thm:sparsify} this includes a
formal proof of the existence of the families with the stated number and
frequency, following the measure argument of
\cite[Appendix~B]{Kundu2026aftereth}; the running time of the
sparsification algorithm is a hypothesis. \Cref{thm:ringcsp} is proved
in Lean in its own development \cite{Gaspers2026ringcsp}, in another
Lean version and cost model, so it enters here as a hypothesis as well. The only axioms used are those of
Lean's standard library and Mathlib (propositional extensionality,
choice and quotient soundness).

\section{AI disclosure}\label{sec:ai-disclosure}

The results, proofs and text of this paper were generated by Anthropic's
Claude (Opus 5.5, Fable 5.2, Sonnet 5.5, Haiku 5.5), in a research
project directed and managed by the author.
The author did not directly intend these results be generated; the goal was to
explore problems that resist subexponential running times via the new \#3-SAT algorithms.

The author's contributions were feedback on
the research and on the paper, small text edits, and requests
for changes. The proofs were also double-checked by independent AI referees. The Lean formalisation of
\cref{sec:lean} was generated by Claude and its statements verified by independent agents. Each formal statement was
also compared with the paper by an independent AI agent, and the proofs are checked by Lean.

\section*{Acknowledgements}

This research was partially funded by the Australian Government through
the Australian Research Council (project DP210103849).

\bibliographystyle{plainurl}
\bibliography{references}

@article{BodlaenderOO18,
  author       = {Hans L. Bodlaender and
                  Hirotaka Ono and
                  Yota Otachi},
  title        = {A faster parameterized algorithm for Pseudoforest Deletion},
  journal      = {Discrete Applied Mathematics},
  volume       = {236},
  pages        = {42--56},
  year         = {2018},
  doi          = {10.1016/J.DAM.2017.10.018},
}

@article{RaiS18,
  author       = {Ashutosh Rai and
                  Saket Saurabh},
  title        = {Bivariate complexity analysis of Almost Forest Deletion},
  journal      = {Theoretical Computer Science},
  volume       = {708},
  pages        = {18--33},
  year         = {2018},
  doi          = {10.1016/J.TCS.2017.10.021},
}

@article{LinFWCFL18,
  author       = {Mugang Lin and
                  Qilong Feng and
                  Jianxin Wang and
                  Jianer Chen and
                  Bin Fu and
                  Wenjun Li},
  title        = {An improved {FPT} algorithm for Almost Forest Deletion problem},
  journal      = {Information Processing Letters},
  volume       = {136},
  pages        = {30--36},
  year         = {2018},
  doi          = {10.1016/J.IPL.2018.03.016},
}

@article{ReedSV04,
  author       = {Bruce A. Reed and
                  Kaleigh Smith and
                  Adrian Vetta},
  title        = {Finding odd cycle transversals},
  journal      = {Operations Research Letters},
  volume       = {32},
  number       = {4},
  pages        = {299--301},
  year         = {2004},
  doi          = {10.1016/J.ORL.2003.10.009},
}

@article{BafnaBF99,
  author       = {Vineet Bafna and
                  Piotr Berman and
                  Toshihiro Fujito},
  title        = {A 2-Approximation Algorithm for the Undirected Feedback Vertex Set
                  Problem},
  journal      = {{SIAM} Journal on Discrete Mathematics},
  volume       = {12},
  number       = {3},
  pages        = {289--297},
  year         = {1999},
  doi          = {10.1137/S0895480196305124},
}

@book{CyganFKLMPPS15,
  author       = {Marek Cygan and
                  Fedor V. Fomin and
                  Lukasz Kowalik and
                  Daniel Lokshtanov and
                  D{\'{a}}niel Marx and
                  Marcin Pilipczuk and
                  Michal Pilipczuk and
                  Saket Saurabh},
  title        = {Parameterized Algorithms},
  publisher    = {Springer},
  year         = {2015},
  doi          = {10.1007/978-3-319-21275-3},
}

@article{XiaoK23,
  author       = {Mingyu Xiao and
                  Shaowei Kou},
  title        = {A 5\emph{k}-vertex kernel for 3-path vertex cover},
  journal      = {Theoretical Computer Science},
  volume       = {959},
  pages        = {113872},
  year         = {2023},
  doi          = {10.1016/J.TCS.2023.113872},
}

@article{MulmuleyVV87,
  author       = {Ketan Mulmuley and
                  Umesh V. Vazirani and
                  Vijay V. Vazirani},
  title        = {Matching is as easy as matrix inversion},
  journal      = {Combinatorica},
  volume       = {7},
  number       = {1},
  pages        = {105--113},
  year         = {1987},
  doi          = {10.1007/BF02579206},
}

@article{CervenyCS24,
  author       = {Radovan Cerven{\'{y}} and
                  Pratibha Choudhary and
                  Ondrej Such{\'{y}}},
  title        = {On kernels for d-path vertex cover},
  journal      = {Journal of Computer and System Sciences},
  volume       = {144},
  pages        = {103531},
  year         = {2024},
  doi          = {10.1016/J.JCSS.2024.103531},
}

@article{CyganNPPRW22,
  author       = {Marek Cygan and
                  Jesper Nederlof and
                  Marcin Pilipczuk and
                  Michal Pilipczuk and
                  Johan M. M. van Rooij and
                  Jakub Onufry Wojtaszczyk},
  title        = {Solving Connectivity Problems Parameterized by Treewidth in Single
                  Exponential Time},
  journal      = {{ACM} Transactions on Algorithms},
  volume       = {18},
  number       = {2},
  pages        = {17:1--17:31},
  year         = {2022},
  doi          = {10.1145/3506707},
}

@article{GuoGHNW06,
  author       = {Jiong Guo and
                  Jens Gramm and
                  Falk H{\"{u}}ffner and
                  Rolf Niedermeier and
                  Sebastian Wernicke},
  title        = {Compression-based fixed-parameter algorithms for feedback vertex set
                  and edge bipartization},
  journal      = {Journal of Computer and System Sciences},
  volume       = {72},
  number       = {8},
  pages        = {1386--1396},
  year         = {2006},
  doi          = {10.1016/J.JCSS.2006.02.001},
}

@article{IwataK21,
  author       = {Yoichi Iwata and
                  Yusuke Kobayashi},
  title        = {Improved Analysis of Highest-Degree Branching for Feedback Vertex
                  Set},
  journal      = {Algorithmica},
  volume       = {83},
  number       = {8},
  pages        = {2503--2520},
  year         = {2021},
  doi          = {10.1007/S00453-021-00815-W},
}

@article{Tsur19,
  author       = {Dekel Tsur},
  title        = {Parameterized algorithm for 3-path vertex cover},
  journal      = {Theoretical Computer Science},
  volume       = {783},
  pages        = {1--8},
  year         = {2019},
  doi          = {10.1016/J.TCS.2019.03.013},
}

@misc{OpenAI2026eth,
  author = {{OpenAI}},
  title = {The Exponential Time Hypothesis Is False},
  howpublished = {OpenAI Math release preprint, revised 25 October 2026},
  year = {2026},
  url = {https://github.com/openai/math/blob/main/preprints/The-Exponential-Time-Hypothesis-is-False-October-25-2026/paper.pdf}
}

@misc{Anthropic2026eth,
  author = {{Claude (Anthropic)}},
  title = {A $2^{o(n)}$ Time Algorithm for 3-{SAT}},
  howpublished = {Hexagon preprint hexagon:2610.00577v1},
  year = {2026},
  url = {https://hexagonmath.org/2610.00577v1}
}

@misc{Wu2026fvscount,
  author = {Mengyang Wu and Minghao Wang},
  title = {Counting Feedback Vertex Sets of All Sizes in Subexponential Time, Conditionally},
  howpublished = {arXiv:2611.02548},
  year = {2026},
  url = {https://arxiv.org/abs/2611.02548},
  primaryClass = {cs.DS}
}

@misc{Kundu2026aftereth,
  author = {Madhumita Kundu and Fahad Panolan and Saket Saurabh and Jie Xue and Meirav Zehavi},
  title = {After {ETH}: Foundations of Subexponential Parameterized Algorithms},
  howpublished = {arXiv:2612.03668v1},
  year = {2026},
  eprint = {2612.03668},
  archivePrefix = {arXiv},
  url = {https://arxiv.org/abs/2612.03668}
}

@inproceedings{LokshtanovSX26,
  author = {Daniel Lokshtanov and Saket Saurabh and Jie Xue},
  title = {The Sparsification Lemma via Measure and Conquer},
  booktitle = {Proceedings of the 2026 Symposium on Simplicity in Algorithms ({SOSA})},
  pages = {291--297},
  publisher = {SIAM},
  year = {2026},
  doi = {10.1137/1.9781611978964.22}
}

@misc{Algolean,
  author = {Shreyas Srinivas and Ethan Ermovick and Tanner Duve and Bashar Hamade and Johannes Tantow and Samuel Schlesinger},
  title = {Algolean: Algorithms and Complexity Library using the Lightweight Query Combinator Framework {Prog}},
  howpublished = {Software, version 1.0.0 (2026-03-17); we use commit 990b18b},
  year = {2026},
  url = {https://github.com/Shreyas4991/Algolean}
}

@article{GowdaLPPS24,
  author       = {Kishen N. Gowda and
                  Aditya Lonkar and
                  Fahad Panolan and
                  Vraj Patel and
                  Saket Saurabh},
  title        = {Improved {FPT} Algorithms for Deletion to Forest-Like Structures},
  journal      = {Algorithmica},
  volume       = {86},
  number       = {5},
  pages        = {1657--1699},
  year         = {2024},
  doi          = {10.1007/S00453-023-01206-Z},
}

@article{CaoCL15,
  author    = {Yixin Cao and Jianer Chen and Yang Liu},
  title     = {On Feedback Vertex Set: New Measure and New Structures},
  journal   = {Algorithmica},
  volume    = {73},
  number    = {1},
  pages     = {63--86},
  year      = {2015},
  doi       = {10.1007/s00453-014-9904-6}
}

@misc{Gaspers2026ringcsp,
  author       = {Serge Gaspers},
  title        = {A Refutation of {\#}{ETH} via Ring {CSPs}, and Its Algorithmic Consequences},
  howpublished = {arXiv:2612.34699v1},
  year         = {2026},
  eprint       = {2612.34699},
  archivePrefix = {arXiv},
  url          = {https://arxiv.org/abs/2612.34699}
}

@misc{Tsur2026hfree,
  author       = {Dekel Tsur},
  title        = {Subexponential parameterized algorithms for graph modification problems},
  howpublished = {arXiv:2612.04656},
  year         = {2026},
  url          = {https://arxiv.org/abs/2612.04656}
}

@article{TaShma15,
  author       = {Noam Ta{-}Shma},
  title        = {A simple proof of the Isolation Lemma},
  journal      = {Electronic Colloquium on Computational Complexity},
  volume       = {{TR15-080}},
  year         = {2015},
  url          = {https://eccc.weizmann.ac.il/report/2015/080},
}

\end{document}